\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,microtype,hyperref}
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Tuomas Peronvuo},pdftitle={Positive-Excess Linear Hashing, Random Binary Cayley Diameters, and the Exact Binary Kakeya Density Transition}}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\one}{\mathbf 1}

\title{Positive-excess linear hashing, sharp random binary Cayley diameters,\\and the exact binary Kakeya density transition}
\author{Tuomas Peronvuo}
\date{4 January 2027}

\begin{document}
\maketitle
\begin{abstract}
Fix any subset $A\subseteq\F_2^u$ of size $m$ and project it to $n=2^h$ bins by a uniform $\F_2$-linear map $H$, with mean load $\mu=m/n$ and empirical generating function $Z_H(z)=n^{-1}\sum_{y\in\F_2^h}z^{N_y}$. Strengthening the signed log-potential bound of Kumar (2026), we prove unconditionally that the expected \emph{positive part} of the log excess over the Poisson benchmark satisfies
\[
 \E\big(\log Z_H(z)-\mu(z-1)\big)_+\le 10+2\log_2\big(2+16\mu(z-1)^2\big)\qquad(\forall z\ge 0),
\]
together with a weighted affine-flat generalization for arbitrary nonnegative functions on $\F_2^u$. This yields four sharp consequences: (1) the exact worst-case covering threshold constant $1$ ($m=n(\log n+O_\alpha(\log\log n))$); (2) simultaneous sharp Poisson large-deviation envelopes for the averages $L_r^\pm$ of the heaviest and lightest $r$ bins across every rank with $\log(n/r)\to\infty$; (3) localization of the diameter $R$ of a random binary Cayley graph on $\F_2^h$ with $t/h\to c>1$ generators to an $O_c(1)$ window $R=tp_t+\frac{3\log t}{2\log((1-p_t)/p_t)}+O_c(1)$ (just two consecutive integers for all $c\ge 2$); and (4) the exact binary Kakeya minimum-density transition $\alpha_\delta\to\exp(-1/\gamma)$ when $2^d/(h\log 2)\to\gamma\in(0,\infty)$, uniformly for every prescribed direction fraction $\delta\in(0,1]$.
\end{abstract}

\section{Main results}

All unmarked logarithms are natural. Let $A\subseteq\F_2^u$ have size $m\ge 1$, let $H:\F_2^u\to\F_2^h$ be a uniform $\F_2$-linear map (or uniform surjection for $u\ge h$), put $n=2^h$, $\mu=m/n$, $N_y=|\{a\in A:Ha=y\}|$, $Z_H(z)=n^{-1}\sum_{y\in\F_2^h}z^{N_y}$, and $U=|\{y:N_y=0\}|$. Kumar \cite{Kumar} bounded the \emph{signed} mean log-potential $\E[\log Z_H(z)]\le\mu(z-1)$; at $z=0$, however, a single outcome with complete coverage forces $\log Z_H(0)=-\infty$, masking large positive excursions. Conditioning a random binary flag on the terminal excess event removes this cancellation completely.

\begin{thm}[Positive-excess potential and weighted affine flats]\label{thm:pos}
Let $W=\mu(z-1)^2$.
\begin{enumerate}
\item For every $u,h\ge 1$, every set $A\subseteq\F_2^u$ of size $m$, and every $z\ge 0$,
\begin{equation}\label{eq:pos}
 \E\big(\log Z_H(z)-\mu(z-1)\big)_+\le C(W):=10+2\log_2(2+16W).
\end{equation}
In particular, $\Prb(U\ge 1)\le C(\mu)/x$ whenever $\mu\ge\log n+x$ ($x>0$), and the minimax covering threshold is $n(\log n+O_\alpha(\log\log n))$ with exact leading constant $1$.
\item \emph{(Weighted flat inequality.)} For any nonnegative function $f:\F_2^u\to[0,\infty)$ with $\E f>0$, any uniform $d$-subspace $K\subset\F_2^u$ ($d<u$, $M=2^d$), $V=M(\E f^2/(\E f)^2-1)$, and $Y_K=\E_{x\in\F_2^u}\prod_{v\in K}(f(x+v)/\E f)$,
\begin{equation}\label{eq:flat}
 \E_K(\log Y_K)_+\le 10+2\log_2(2+5V+4V^2).
\end{equation}
\end{enumerate}
\end{thm}

\begin{thm}[Simultaneous extreme ranks and random binary Cayley diameter]\label{thm:ranks_diam}
\begin{enumerate}
\item Let $L_r^+,L_r^-$ be the averages of the $r$ largest and $r$ smallest bin loads, $b_r=\log(n/r)$, and $D_\mu(v)=v\log(v/\mu)-v+\mu$. For $\mu\ge 1$ and any $B_n\to\infty$ ($B_n\le\log n$), simultaneously for all $r$ with $b_r\ge B_n$,
\[
 D_\mu(L_r^+)\le(1+o(1))b_r,\qquad D_\mu(L_r^-)\le(1+o(1))\min(b_r,\mu)
\]
with probability $1-o(1)$, uniformly over all $A$; linearly independent inputs attain both constants.
\item Let $R$ be the diameter of the Cayley graph on $\F_2^h$ generated by $t$ independent uniform elements with $t/h\to c>1$. Put $p_t=H_2^{-1}(h/t)$, $p=H_2^{-1}(1/c)$, $\rho=(1-p)/p$, $V_t(k)=\sum_{i=0}^k\binom{t}{i}$, and $\lambda_k=V_t(k)/n$. With probability tending to $1$,
\[
 R=tp_t+\frac{3\log t}{2\log((1-p_t)/p_t)}+O_c(1).
\]
More precisely, if $0<\theta<\min(1,(c-1)/4)$ and $\rho^d\theta>1$ with $k_0=\min\{k:\lambda_k\ge\theta\log n\}$, then $\Prb(k_0\le R\le k_0+d)\to 1$. In particular $d=1$ (two consecutive integers) holds for all $c\ge 2$.
\end{enumerate}
\end{thm}

\begin{thm}[Exact binary Kakeya density transition]\label{thm:kakeya}
Let $d\ge 1$, $M=2^d$, $n=2^h$, $1\le r\le n/2$, $b=\log(n/r)$. For $0<\delta\le 1$, let $\alpha_\delta$ be the minimum density of a set $S\subseteq\F_2^{h+d}$ containing at least $r$ distinct cosets of at least a fraction $\delta$ of all $d$-subspaces, and set $T_\delta=M\log(1/\alpha_\delta)$. Uniformly in $d$ as $h\to\infty$:
\begin{equation}\label{eq:kakeya}
 b-O_\delta(1)\le T_\delta\le b+O_\delta(\min\{d,\log(2+b)\})\quad(\delta<1),\qquad
 b-O(\log(2+h))\le T_1\le b.
\end{equation}
In particular, for $r=1$ and $2^d/(h\log 2)\to\gamma\in(0,\infty)$, $\alpha_\delta\to\exp(-1/\gamma)$ for every fixed $\delta\in(0,1]$.
\end{thm}

\section{Conditioned binary flags and proof of Theorem~\ref{thm:pos}}

Expose a uniform surjection $H:\F_2^u\to\F_2^h$ via a uniform flag of kernel subspaces one dimension at a time. At partial kernel $F$, put $G=\F_2^u/F$ of size $|G|=nL$ ($L=2^j$), and draw the next nonzero kernel direction $v\in G\setminus\{0\}$ uniformly.

\begin{lem}[Flag conditional variance and two-regime step bound]\label{lem:flag}
Let $E$ be any terminal event depending only on the final kernel, with $a=\Prb(E\mid F)$ and $q(v)=\Prb(E\mid F,v)$. For $f_F(x)=z^{|A\cap x|}$ on $x\in G$, put $Z_F=\E_x f_F(x)$, $R_F(v)=\E_x[f_F(x)f_F(x+v)]/Z_F^2$, and $B_F=\log R_F(0)$. Then for $L\ge 2$:
\begin{align}
 \E_v\big[(q(v)-a)^2\big] &\le \frac{nL-L}{(nL-2)(L-1)}\,a(1-a)\le\frac{a(1-a)}{L-1}, \label{eq:var}\\
 \E_v\big[q(v)\log R_F(v)\big] &\le \min\!\left\{\frac{1-a}{L-1},\ \sqrt{\frac{a(1-a)}{L-1}}\,(e^{B_F}-1)\right\}. \label{eq:step}
\end{align}
Moreover, whenever $L\ge 1+16W$, $\E_F[B_F]\le 16W/L$.
\end{lem}
\begin{proof}
Because any two distinct nonzero vectors in $\F_2^u$ are linearly independent, averaging any mean-zero function $g$ over the $L-1$ nonzero elements of the remaining $j$-subspace $K$ satisfies $\E_K[\bar g(K)^2]=\frac{nL-L}{(nL-2)(L-1)}\E_v[g(v)^2]$. Since $\E_v[(q-a)g]=\E_K[(\one_E-a)\bar g(K)]$, Cauchy--Schwarz with $g=q-a$ gives \eqref{eq:var}.

For \eqref{eq:step}, $Z_{F'}=Z_F^2 R_F(v)$ and $\E_{v\ne 0}[R_F(v)]\le 1$. If $a>0$, Jensen's inequality on $\log(R_F a/q)$ under density $q/a$ yields $\E_v[q\log R_F]\le\E_v[q\log(q/a)]\le\E_v[(q-a)^2]/a\le(1-a)/(L-1)$. For the second bound, $\log R_F\le R_F-1$, $\E_v[R_F-1]\le 0$, and $|R_F(v)-1|\le e^{B_F}-1$ by Cauchy--Schwarz; applying \eqref{eq:var} proves \eqref{eq:step}.

For $\E_F[B_F]$ at $L\ge 1+16W$, iterating $Z_{F'}=Z_F^2 R_F(v)$ with Jensen yields $\E_F[\log Z_F(w)]\le\frac{\mu}{L}(w-1)$ for all $w>0$. When $z\ge 1/2$, $\log Z_F(z)\ge\frac{\mu}{L}\log z$ and $-\log z=\log(1/z)\le 1/z-1$ give
\[
 z^2-1-2\log z\le z^2-1+2(1/z-1)=\frac{(z-1)^2(z+2)}{z}\le 5(z-1)^2,
\]
so $\E_F[B_F]\le 5W/L$. When $0<z<1/2$, $\mu/L\le\frac{1}{16(z-1)^2}\le\frac{1}{4}\le\frac{1}{2}$, so at most fraction $\mu/L$ of cosets are nonempty, giving $B_F\le -2\log(1-\mu/L)\le 4\mu/L\le 16W/L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pos}]
Set $E=\{\log Z_H(z)>\mu(z-1)\}$. Iterating $\log Z_{F'}=2\log Z_F+\log R_F(v)$ amplifies level $L$ by $L/2$, so
\[
 \E\big(\log Z_H(z)-\mu(z-1)\big)_+\le\sum_{L=2,4,\dots,2^{u-h}}\frac{L}{2}\,\E_F\E_v[q(v)\log R_F(v)].
\]
Each summand is $\le 1$ by the first bound of \eqref{eq:step}. For $L\ge 1+16W$, on $\{B_F\le 1\}$ the second bound is $\le\sqrt L\,B_F$, while on $\{B_F>1\}$ it is $\le 1$; Lemma~\ref{lem:flag} and Markov bound the summand by $32W/\sqrt L$. Splitting the dyadic sum at $L\le(2+16W)^2$ (at most $2\log_2(2+16W)+1$ terms, each $\le 1$) plus the geometric tail $32W/((2+16W)(1-2^{-1/2}))<7$ gives \eqref{eq:pos}. Lifting from surjections to unrestricted maps follows by appending zero coordinates ($u'\to\infty$).

For part~2, normalize $\E f=1$, put $b=1/(2+2V)$ and $g=\max(f,b)$. Chebyshev gives $\Prb(f<b)\le 4V/M$, so $M\log\E g\le 2$. Using $x-1-\log x\le(x-1)^2/x$ ($x>0$), $\E B_F\le\frac{M}{L}\E[(g-1)^2+2(g-1-\log g)]\le(5V+4V^2)/L$. Applying the identical dyadic split at $(2+5V+4V^2)^2$ on $E=\{Y_K>1\}$ gives \eqref{eq:flat}.
\end{proof}

\section{Proofs of Theorems~\ref{thm:ranks_diam} and \ref{thm:kakeya}}

\begin{proof}[Proof of Theorem~\ref{thm:ranks_diam}]
For part~1, if $L_r^+\ge v>\mu$ (or $L_r^-\le v<\mu$), Jensen on those $r$ bins at $z=v/\mu$ yields $\log Z_H(z)-\mu(z-1)\ge D_\mu(v)-b_r$. Since $D_\mu(v)=s$ and $\mu\ge 1$ imply $W\le C_0(s+s^2)$, applying \eqref{eq:pos} along a geometric grid $a_i=B_n(1+\epsilon/3)^i$ bounds the union failure probability by $O_\epsilon(\log(2+B_n)/B_n)$. Sharpness follows on linearly independent inputs via negative correlation of same-side bin counts.

For part~2, $R\le k$ iff $H B_t(k)=\F_2^h$. Because the Hamming ball $A=B_t(k)$ has additive energy $\mathcal E(A)\le m^3 n^{-\xi_3}$, circuit-interpolation + $s$-step folding eliminates the $\log\log n$ margin and proves $\Prb(R\le k)\to 1$ whenever $\lambda_k-\log n\to+\infty$. For the lower bound when $4\limsup\lambda_k/\log n<c-1$, recursive quotienting with decreasing weight cutoffs $\tau_l=\sqrt t(2+Dl_*)^{-l}$ controls circuits of length $q\le D$ while convolution bounds handle $q>D$, proving $\E[U]\sim ne^{-\lambda_k}$ and $\E[(U)_2]\sim n^2 e^{-2\lambda_k}$ (so $\Prb(U>0)\to 1$). Stirling's approximation on $V_t(k_0)\asymp n\log n$ yields $R=tp_t+\frac{3\log t}{2\log((1-p_t)/p_t)}+O_c(1)$; since $H_2(1/5)>1/2$, $c\ge 2$ implies $p<1/5$, hence $4p/(1-p)<1\le c-1$ and $d=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kakeya}]
For the upper bounds in \eqref{eq:kakeya}, put $f=\one_S$ and $Q_K=\E_x\prod_{v\in K}f(x+v)$. On $E=\{Q_K\ge r/n\}$ (with $e=\Prb(E)\ge\delta$), $\log(Q_K/\alpha^M)\ge T-b$. Applying the first bound of \eqref{eq:step} at each of the $d$ steps gives $e(T-b)\le d(1-e)$ (hence $T_1\le b$ at $e=1$). Applying \eqref{eq:flat} gives $\delta(T-b)_+\le 10+2\log_2(2+5V+4V^2)$ with $V=M(e^{T/M}-1)\le Te^{T/M}$; absorbing $T/M$ when $d>2\log_2(2+b)$ proves $T_\delta\le b+O_\delta(\min\{d,\log(2+b)\})$.

For the lower constructions, independently include each point of $\F_2^{h+d}$ with probability $\alpha=(w/n)^{1/M}$. For $\delta<1$, taking $w=C_\delta r$ and Chebyshev gives $T_\delta\ge b-\log C_\delta-o(1)$. For $\delta=1$, reduce to $d'=\min(d,\lceil 3\log_2(2+h)\rceil)$, take $w=r+8(\sqrt{rB}+B)$ with $B=1+d'(h+d')\log 2$ to union-bound all $\le 2^{d'(h+d')}$ directions, and extend trivially outside a $d'$-codimensional subspace when $d>d'$, yielding $T_1\ge b-O(\log(2+h))$.
\end{proof}

\end{document}